\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\arsinh}{arsinh}
\newcommand{\dd}{\,d}
\newcommand{\R}{\mathbb{R}}

\title{Sharp asymptotics for mean boundary distance\\
in thin planar convex bodies}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $\theta$ be the mean distance between two independent points chosen
uniformly by arclength on the boundary of a planar convex body of area
$A$ and perimeter $P$. At prescribed $a=A/P^2$, we prove that the
infimum of $\theta/P-1/6$ is
\[
  4a^2\log(1/a)-(6+4\log 2)a^2+o(a^2)
  \qquad (a\downarrow0).
\]
Rectangles attain both terms asymptotically. A uniform expansion identifies
the leading coefficient in terms of the section lengths perpendicular to
a diameter. It is asymptotically minimal precisely when these lengths,
divided by their mean, converge to one in $L^2$ on the rescaled diameter.
\end{abstract}



\section{Introduction}

Let $K\subset\R^2$ be a compact convex set with nonempty interior.
Write $A=A(K)$ for its area, $P=P(K)$ for its perimeter, and $ds$ for
arclength on $\partial K$. The mean Euclidean distance between two
independent points with law $ds/P$ is
\[
 \theta(K)=\frac{E(K)}{P^2},\qquad
 E(K)=\int_{\partial K}\int_{\partial K}|p-q|\dd s(p)\dd s(q).
\]
The sharp perimeter bounds are
\[
 \frac16<\frac{\theta(K)}{P}\le \frac{2}{\pi^2}.
\]
Tokmachev \cite{Tokmachev} proved the upper bound, with equality only
for disks. Shen \cite[Theorem~1.1 and p.~10]{Shen} proved the strict
lower bound and showed that rectangles collapsing to a segment approach
the constant $1/6$.

How closely can a body of given area and perimeter approach the lower
bound? Both the constraint and the deficit can be expressed in terms of
similarity invariants. Put
\[
 a(K)=\frac{A}{P^2},\qquad D(K)=\frac{\theta(K)}{P}-\frac16,
 \qquad m(a)=\inf_{a(K)=a}D(K).
\]
All logarithms are natural.

\begin{theorem}\label{thm:main}
As $a\downarrow0$,
\begin{equation}\label{eq:main}
 m(a)=4a^2\log(1/a)-(6+4\log 2)a^2+o(a^2).
\end{equation}
For a rectangle $R_a$ with $a(R_a)=a$, one has
$D(R_a)-m(a)=o(a^2)$.
\end{theorem}

To describe the bodies attaining the leading term, rescale $K$ so that
a chosen diameter has endpoints $(0,0)$ and $(1,0)$. Let $h(x)$ be the
length of the vertical section at $x$. In these coordinates the area $A$
is also the mean of $h$ on $[0,1]$. Write $H=h/A$.

\begin{theorem}\label{thm:width}
Uniformly over all such bodies and all choices of diameter,
\begin{equation}\label{eq:uniform}
 D(K)=4a^2\log(1/a)\left(1+\int_0^1(H(x)-1)^2\dd x\right)+O(a^2)
 \qquad (a\downarrow0).
\end{equation}
In particular, along any sequence with $a\to0$,
\[
 \frac{D(K)}{4a^2\log(1/a)}\longrightarrow1
 \quad\Longleftrightarrow\quad H\longrightarrow1
 \quad\text{in } L^2(0,1).
\]
\end{theorem}

For example, for a triangle the diameter is a longest side and $H$ is
piecewise linear with a single peak of height $2$. Since $\int_0^1 H^2=4/3$
regardless of the position of the peak, every triangle satisfies
\[
 D(K)=\frac{16}{3}a^2\log(1/a)+O(a^2)\qquad(a\downarrow0).
\]

The proof separates the horizontal distance between two boundary points
from the correction due to their vertical separation. Pairs on opposite
graphs with nearly equal horizontal coordinates produce the logarithm in
\eqref{eq:uniform}. Once $H$ tends to one, the rescaled midpoints of the
sections can still approach an inclined line in the interior. We show
that the contribution of its slope to the vertical correction cancels
the corresponding loss in the horizontal energy. A separate inequality
for monotone slopes controls the excess arclength near the two ends of
the diameter. This gives the second term in \eqref{eq:main} without
using the perimeter lower bound.

\section{Projected arclength and horizontal distance}

We use the diameter normalization until the final rectangle calculation.
The two closed unit disks centered at the endpoints contain $K$, so its
horizontal projection is $[0,1]$ and both end sections are singletons.
Since $K$ contains the diameter, its boundary consists of the graphs of
$f$ and $-g$, where $f,g$ are nonnegative concave functions with zero
end values. The disk constraints give continuity at the endpoints.
The concave function $h=f+g$ is positive somewhere and hence throughout
$(0,1)$. The graphs therefore meet only at their endpoints. Put
\[
 F=f/A,\qquad G=g/A,\qquad H=F+G,\qquad C=(F-G)/2.
\]
Thus $C$ is the height of the section midpoint divided by $A$.
Unspecified horizontal integrals are over $[0,1]$ in each variable.

For any continuous nonnegative concave $u$ on $[0,1]$ with zero end
values, the triangle with vertex at a maximum gives $\max u\le 2\int u$.
The secant inequalities give
\begin{equation}\label{eq:slope}
 -\frac{u(x)}{1-x}\le u'(x)\le\frac{u(x)}{x}
 \quad\text{for a.e. }x\in(0,1).
\end{equation}
The derivative has a nonincreasing representative. On compact interior
intervals $u$ is Lipschitz. Integrating $u'$ on either side of a maximum
and passing to the endpoints by monotonicity on each piece gives
$\int |u'|=2\max u$ and $u(x)=\int_0^x u'(t)\dd t$. Thus $u$ is
absolutely continuous and the graph arclength formula
$ds=\sqrt{1+u'^2}\dd x$ holds up to the endpoints. In particular,
\begin{equation}\label{eq:bounds}
 0\le F,G\le H\le2,\qquad \int H=1,\qquad
 \int (|F'|+|G'|)\le4.
\end{equation}

Write
\[
 e(v)=\sqrt{1+v^2}-1,\qquad
 d\nu(x)=\big(e(f'(x))+e(g'(x))\big)\dd x,\qquad s=\int d\nu.
\]
The projection of arclength onto the diameter is $2\dd x+d\nu(x)$.
Since $0\le e(v)\le\min\{|v|,v^2/2\}$,
\begin{equation}\label{eq:perimeter}
 P=2+s,\qquad 0\le s\le4A.
\end{equation}
Both coordinate ranges have length at most one, so $A\le1$ and $P\le6$.
It follows first that $A=aP^2=O(a)$ and then that
$P=2+O(a)$ and $A=4a+O(a^2)$.

Let $E_x$ denote the integral defining $E$ with horizontal distance in
place of Euclidean distance. Set
\[
 T=E-E_x,\qquad W=\int x(1-x)\dd\nu(x),\qquad
 Q=\iint(1-|x-y|)\dd\nu(x)\dd\nu(y).
\]
Integrating $|x-y|$ against the projected measures and using
$\int|x-y|\dd y=1/2-x(1-x)$ gives
\[
 E_x=\frac43+2s-4W+s^2-Q.
\]
Consequently,
\begin{equation}\label{eq:split}
 E-\frac{P^3}{6}=T-4W-Q-\frac{s^3}{6}.
\end{equation}
Clearly $0\le Q\le s^2$. To bound $W$ we need an estimate that allows
unbounded slopes.

\begin{lemma}\label{lem:cap}
Suppose $v$ is nonnegative, nonincreasing and integrable on $(0,d)$.
If $0\le\eta\le e(v)$ is measurable, then
\begin{equation}\label{eq:cap}
 \left(\int_0^d\eta(t)\dd t\right)^2+4\int_0^d t\eta(t)\dd t
 \le \left(\int_0^d v(t)\dd t\right)^2.
\end{equation}
\end{lemma}

\begin{proof}
It suffices to take $\eta=e(v)$. For $u\ge w\ge0$ the expression
$uw-e(u)e(w)$ is nondecreasing in $u$, since $e'(u)\le1$ and $e(w)\le w$.
At $u=w$ it equals $2e(w)$. Hence
\begin{align*}
 \left(\int_0^d v\right)^2-\left(\int_0^d e(v)\right)^2
 &=2\int_0^d\int_0^t
 \big[v(z)v(t)-e(v(z))e(v(t))\big]\dd z\dd t\\
 &\ge4\int_0^d t e(v(t))\dd t .
\end{align*}
Both products are integrable because $e(v)\le v$.
\end{proof}

For $u=f,g$, apply Lemma~\ref{lem:cap} on $(0,1)$ to $(u')_+$ and
to the positive part of the derivative of $t\mapsto u(1-t)$, where
$z_+=\max\{z,0\}$. Each of these slopes integrates to $\max u$.
Using $x(1-x)\le x$ for the first and $x(1-x)\le1-x$ for the second
and dropping the squared integrals on the left gives
\begin{equation}\label{eq:rough}
 4W\le2\big((\max f)^2+(\max g)^2\big)\le8A^2,
 \qquad Q\le16A^2.
\end{equation}
At each end of the diameter we will later retain the square in
\eqref{eq:cap} to estimate $W$ and $Q$ together.

\section{The transverse correction}

The next expansion separates the contributions of the section lengths
and the section midpoints. Define
\begin{align*}
 B(H)&=\int H(x)^2\big[1+\log(4x(1-x))-2\log H(x)\big]\dd x,\\
 J(C)&=2\iint\frac{(C(x)-C(y))^2}{|x-y|}\dd x\dd y,
\end{align*}
with $0^2\log0=0$.

\begin{proposition}\label{prop:transverse}
As $A\downarrow0$, uniformly in the body and the diameter,
\begin{equation}\label{eq:transverse}
 \frac{T}{A^2}
 =2\log(1/A)\int H^2+B(H)+J(C)+O\big(A\log(1/A)\big).
\end{equation}
Both $|B(H)|$ and $J(C)$ are bounded by absolute constants.
\end{proposition}

\begin{proof}
The bound for $B$ follows from \eqref{eq:bounds}, the continuity of
$u^2\log u$ at zero under our convention, and the integrability of the
endpoint logarithms. For an absolutely continuous function $U$ and
$0<t<1$, integration of $|U'|$ over $[x,x+t]$ and a change of order give
\begin{equation}\label{eq:translate}
 \int_0^{1-t}|U(x+t)-U(x)|\dd x\le t\int |U'|.
\end{equation}
Since $|C|\le1$ and $\int |C'|\le2$, the corresponding integral of
$|C(x+t)-C(x)|^2$ is at most $4t$. In particular,
\begin{equation}\label{eq:diagonal}
 2\iint_{|x-y|<d}\frac{(C(x)-C(y))^2}{|x-y|}\dd x\dd y
 \le16d\qquad (0<d\le1).
\end{equation}

For $t\ge0$ put $k_t(z)=\sqrt{t^2+z^2}-t$. For any vertical difference
$z$ between boundary points, $|z|\le4A$, so for $t>0$
\[
 0\le k_t(z)\le \min\{4A,8A^2/t\}.
\]
With $t=|x-y|$, the integral of this bound in $y$ is
$O(A^2\log(1/A))$ uniformly in $x$, by splitting at $t=A$.
Expand each graph arclength measure as $dx$ plus its excess. The terms
in $T$ with one excess factor are $O(sA^2\log(1/A))$ in total, and those
with two are bounded by $4As^2$. Thus, writing $Z_1=F$ and $Z_2=-G$,
we have by \eqref{eq:perimeter}
\begin{equation}\label{eq:flat}
 T=\iint\sum_{i,j=1}^2 k_{|x-y|}\big(A(Z_i(x)-Z_j(y))\big)\dd x\dd y
   +O\big(A^3\log(1/A)\big).
\end{equation}

We compare the sum in \eqref{eq:flat} with
$k_t(AH(x))+k_t(AH(y))$, where $t=|x-y|>0$. For the quadratic
parts of the kernels, the identity $Z_i=C\pm H/2$ gives
\begin{equation}\label{eq:quadratic}
 \sum_{i,j=1}^2 (Z_i(x)-Z_j(y))^2-H(x)^2-H(y)^2
 =4(C(x)-C(y))^2.
\end{equation}
For the remainders put $R_t(z)=A^{-2}k_t(Az)-z^2/(2t)$. If $|z|\le4$,
\[
 |R_t'(z)|=|z|\left(\frac1t-\frac1{\sqrt{t^2+A^2z^2}}\right)
 \le32\min\{t^{-1},A^2t^{-3}\}.
\]
The two arguments of $R_t$ from points on the same graph differ from
zero by $|F(x)-F(y)|$ and $|G(x)-G(y)|$, respectively. By evenness
the other two arguments are $F(x)+G(y)$ and $F(y)+G(x)$. The absolute differences
from $H(x)$ and $H(y)$, respectively, are both $|G(x)-G(y)|$. Since $R_t(0)=0$, the integral of the absolute error in replacing
the four remainders by $R_t(H(x))+R_t(H(y))$ is at most a constant times
\[
 \int_0^1\min\{t^{-1},A^2t^{-3}\}
 \sum_{U\in\{F,G\}}\int_0^{1-t}|U(x+t)-U(x)|\dd x\dd t.
\]
By \eqref{eq:bounds} and \eqref{eq:translate} this is bounded by
$4\int_0^1\min\{1,A^2/t^2\}\dd t=O(A)$. The subtraction in
\eqref{eq:quadratic} takes place pointwise, before integration against
$1/(2t)$. Its contribution is exactly $J(C)$.

Set $I(l,z)=\int_0^l k_t(z)\dd t$. By symmetry the two comparison
kernels have the same integral, so
\begin{equation}\label{eq:reference}
 \begin{split}
 \frac{T}{A^2}
 &=\frac{2}{A^2}\int\big[I(x,AH(x))+I(1-x,AH(x))\big]\dd x\\
 &\quad +J(C)+O\big(A\log(1/A)\big).
 \end{split}
\end{equation}
For $l,z>0$, direct integration gives
\begin{align}
 2I(l,z)&=l\sqrt{l^2+z^2}-l^2+z^2\arsinh(l/z)\notag\\
 &=z^2\left[\frac12+\log(2l/z)+\rho(l/z)\right],\label{eq:primitive}\\
 \rho(r)&=-\frac{1}{2(\sqrt{1+r^2}+r)^2}
 +\log\frac{1+\sqrt{1+r^{-2}}}{2}.\notag
\end{align}
For $r\ge1$ the logarithm lies between $0$ and $1/(4r^2)$, so
$\rho(r)=O(r^{-2})$. For $0<r<1$ we have
$\rho(r)=O(1+|\log r|)$. With $z=AH(x)\le2A$ and $l=x$ or $1-x$,
these estimates bound $H(x)^2|\rho(l/z)|$ by a constant times
\[
 \begin{cases}
 1+\log(2A/l),&0<l<2A,\\
 A^2/l^2,&2A\le l\le1.
 \end{cases}
\]
The integral of this bound is $O(A)$. Substituting
\eqref{eq:primitive} into \eqref{eq:reference} now gives
\eqref{eq:transverse}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:width}]
Combining \eqref{eq:perimeter}, \eqref{eq:split}, \eqref{eq:rough} and
Proposition~\ref{prop:transverse}, we get
\[
 D(K)=\frac{A^2}{P^3}\left[2\log(1/A)\int H^2+O(1)\right].
\]
Here $A^2/P^3=a^2P$, $\log(1/A)=\log(1/a)-2\log P$ and $P=2+O(a)$.
Since $\int H^2=1+\int(H-1)^2\le2$, these substitutions give
\eqref{eq:uniform}. After division by $4a^2\log(1/a)$ the error tends
uniformly to zero, proving the equivalence.
\end{proof}

\section{The horizontal loss for nearly constant section lengths}

The bounds in \eqref{eq:rough} suffice for the leading term. For the
next term we estimate the horizontal loss together with the midpoint
contribution.

\begin{lemma}\label{lem:loss}
Along any sequence with $A\to0$ and $H\to1$ in $L^2(0,1)$,
\begin{equation}\label{eq:loss}
 B(H)\longrightarrow 2\log 2-1,\qquad
 \limsup\left(\frac{4W+Q}{A^2}-J(C)\right)\le2.
\end{equation}
\end{lemma}

\begin{proof}
From any subsequence we can extract a further subsequence on which $F,G$
converge locally uniformly in $(0,1)$. Indeed, \eqref{eq:slope} and
\eqref{eq:bounds} give uniform Lipschitz bounds on each compact interior
interval, so a diagonal selection applies. The two limits are concave and
their sum is identically one by the $L^2$ hypothesis and continuity.
Each limit is therefore also convex. For some $b,c\in\R$ we have
\[
 F(x)\longrightarrow c+bx,\qquad
 G(x)\longrightarrow1-c-bx,\qquad
 C(x)\longrightarrow c-\tfrac12+bx.
\]
At every common differentiability point of the sequence, the derivative
of each concave function lies between the slopes of its left and right
secants of any fixed sufficiently small length. Passing to the limit in
these secants gives $F'\to b$ and $G'\to-b$ almost everywhere.

Dominated convergence gives
\[
 B(H)\longrightarrow 1+\log4+\int\log(x(1-x))\dd x=2\log2-1.
\]
For $J$ we use dominated convergence away from the diagonal and then
\eqref{eq:diagonal} to obtain
\begin{equation}\label{eq:tilt}
 J(C)\longrightarrow 2b^2\iint |x-y|\dd x\dd y=\frac{2b^2}{3}.
\end{equation}

Fix $0<d<1/4$ and partition the diameter into $L=[0,d]$,
$M=(d,1-d)$ and $R=[1-d,1]$. Write $s_I=\nu(I)$ and
$W_I=\int_I x(1-x)\dd\nu(x)$. On $M$ the normalized derivatives are
uniformly bounded for fixed $d$. Since
\[
 \frac{e(Au)}{A^2}=\frac{u^2}{1+\sqrt{1+A^2u^2}},
\]
the density of $\nu/A^2$ tends almost everywhere on $M$ to $b^2$
and is bounded there by a constant depending only on $d$. Thus
\begin{equation}\label{eq:middle}
 s_M=O_d(A^2),\qquad
 \frac{4W_M}{A^2}\longrightarrow4b^2\int_d^{1-d}x(1-x)\dd x.
\end{equation}
The kernel of $Q$ is at most $1$ everywhere and at most $2d$ on
$L\times R$ and $R\times L$. It follows that
\begin{equation}\label{eq:pairs}
 Q\le s_L^2+s_R^2+4d\,s_Ls_R+2s s_M.
\end{equation}

To estimate $4W_I+s_I^2$ for either $I=L$ or $I=R$, measure distance
$t$ inwards from the endpoint, so $x_L(t)=t$ and $x_R(t)=1-t$.
Write $u_1(t)=f(x_I(t))$ and $u_2(t)=g(x_I(t))$. On $(0,d)$ put
\[
 v_i=(u_i')_+,\qquad w_i=(-u_i')_+,\qquad
 v=v_1+v_2,\qquad \eta=e(v_1)+e(v_2).
\]
The function $v$ is nonincreasing. Also $\eta\le e(v)$, since the
derivative of $e$ is increasing and $e(0)=0$. Thus we can apply
Lemma~\ref{lem:cap} to the two rises together.

Each $u_i$ extends in this coordinate to a concave function on $[0,1]$
vanishing at both ends. By \eqref{eq:slope},
$w_i(t)\le 2A/(1-d)$ on $(0,d)$ almost everywhere. Since
$\int_0^d v_i=u_i(d)+\int_0^d w_i$, we obtain
\begin{align}
 r&:=\int_0^d v\le AH(x_I(d))+\frac{4Ad}{1-d},\notag\\
 q&:=s_I-\int_0^d\eta
   =\sum_{i=1}^2\int_0^d e(w_i)\le\frac{4A^2d}{(1-d)^2}.
 \label{eq:fall}
\end{align}
Using $x(1-x)=t(1-t)\le t$ and \eqref{eq:cap} yields
\begin{align*}
 4W_I+s_I^2
 &\le4\int_0^d t\eta(t)\dd t+\left(\int_0^d\eta\right)^2
     +4dq+2s_Iq\\
 &\le r^2+4dq+2s_Iq.
\end{align*}
For fixed $d$, local uniform convergence gives $H(x_I(d))\to1$.
Using \eqref{eq:fall} and $s_I\le4A$, we conclude that
\begin{equation}\label{eq:end}
 \limsup\frac{4W_I+s_I^2}{A^2}
 \le\left(1+\frac{4d}{1-d}\right)^2+\frac{16d^2}{(1-d)^2}.
\end{equation}

In \eqref{eq:pairs}, $4d\,s_Ls_R\le d s^2\le16dA^2$ and
$2s s_M=o(A^2)$ at fixed $d$. Combining \eqref{eq:middle},
\eqref{eq:pairs} and \eqref{eq:end}, then letting $d\downarrow0$, gives
\[
 \limsup\frac{4W+Q}{A^2}
 \le 2+4b^2\int x(1-x)\dd x=2+\frac{2b^2}{3}.
\]
The last term cancels with \eqref{eq:tilt}. This proves
\eqref{eq:loss} on the extracted subsequence, with a bound independent
of $b$ and $c$. Since the initial subsequence was arbitrary, the lemma
follows.
\end{proof}

\section{The sharp second term}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We first prove that along every sequence with $A\to0$ in diameter
normalization,
\begin{equation}\label{eq:lower}
 \liminf\left(\frac{E-P^3/6}{A^2}-2\log(1/A)\right)\ge2\log2-3.
\end{equation}
Indeed, by \eqref{eq:split} and \eqref{eq:transverse},
\begin{equation}\label{eq:center}
 \begin{split}
 \frac{E-P^3/6}{A^2}-2\log(1/A)
 &=2\log(1/A)\int(H-1)^2\\
 &\quad+B(H)+J(C)-\frac{4W+Q}{A^2}+o(1).
 \end{split}
\end{equation}
The second line is uniformly bounded by \eqref{eq:rough} and
Proposition~\ref{prop:transverse}. Thus the liminf cannot be $-\infty$.
If it is finite, pass to a subsequence realizing it. Then
$\int(H-1)^2=O(1/\log(1/A))$, so Lemma~\ref{lem:loss} applies.
Dropping the nonnegative first term on the right of \eqref{eq:center}
gives the lower bound $(2\log2-1)-2$ in \eqref{eq:lower}.

Now $D=(E-P^3/6)/P^3$ and $A=aP^2$, so \eqref{eq:lower} gives
\begin{align}
 D&\ge a^2P\big[2\log(1/a)-4\log P+2\log2-3-o(1)\big]\notag\\
  & =4a^2\log(1/a)-(6+4\log2)a^2-o(a^2),
 \label{eq:converted}
\end{align}
where $P=2+O(a)$ and $a\log(1/a)\to0$. For any sequence of feasible
$a\downarrow0$, choose bodies with $D\le m(a)+a^3$. Such a choice is
possible since $D\ge-1/6$. Applying \eqref{eq:converted} to these bodies
proves the same lower bound for $m(a)$.

For the matching upper bound take the rectangle $[0,1]\times[0,w]$,
now using its long side as horizontal axis. Its perimeter is $2+2w$ and
the projected arclength is $2\dd x+w\delta_0+w\delta_1$. The algebra
giving \eqref{eq:split} applies to this measure with
$s=2w$, $W=0$ and $Q=2w^2$. The two ordered pairs of opposite horizontal
sides contribute to $T$ the quantity
\begin{align*}
 4\int_0^1(1-t)k_t(w)\dd t
 &=4I(1,w)-\frac43\big[(1+w^2)^{3/2}-1-w^3\big]\\
 &=w^2\big[2\log(1/w)+2\log2-1\big]+O(w^3),
\end{align*}
by \eqref{eq:primitive} and direct integration of $t k_t(w)$.
Two points on the same horizontal side give zero correction.
Since all vertical differences are at most $w$ in magnitude, the
ordered pairs with one horizontal and one vertical side contribute at
most $8w I(1,w)=O(w^3\log(1/w))$. Pairs with both points on vertical
sides contribute at most $4w^3$, since $k_t(z)\le|z|$. Hence
\[
 E-\frac{P^3}{6}=w^2\big[2\log(1/w)+2\log2-3+o(1)\big].
\]
The function $a=w/(2+2w)^2$ increases strictly from $0$ to $1/16$ as
$w$ runs from $0$ to $1$. Thus rectangles realize every sufficiently
small prescribed $a$. With $A=w$ and $P=2+2w=2+O(a)$ the conversion
in \eqref{eq:converted} now holds with equality up to $o(a^2)$.
This proves both assertions.
\end{proof}

\bibliographystyle{amsplain}
\bibliography{refs}
\end{document}